\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,fancyhdr}
\usepackage[hidelinks,bookmarksnumbered,unicode]{hyperref}
\hypersetup{pdftitle={Golden-Rotation First-Entrance Matrices and Their Complete Smith Normal Forms at Fibonacci Scales},pdfauthor={Chunqing Liu, Chuyu Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\ph}{\varphi}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\Et}{\mathcal E}
\newcommand{\LN}{\mathcal L}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\snf}{SNF}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\newcommand{\ZZ}{\sim_{\Z}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{16.5}{20}\selectfont\bfseries Golden-Rotation First-Entrance Matrices and Their\\[3pt]Complete Smith Normal Forms at Fibonacci Scales\par}
\medskip
{\large Chunqing Liu \quad and \quad Chuyu Liu\par}
\smallskip
{\small\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\end{center}
\begingroup\small
\noindent\textbf{Abstract.} For the golden ratio $\ph$, the $(p,q)$ entry of our matrix is the least $k\ge0$ with $p+km>0$ and $\fl{(p+km)\ph}\equiv q\pmod m$, where $0\le p,q<m$. We determine its complete Smith normal form for $m=F_n$. For $n\ge5$ the only possible nonzero factors other than $1$ are $F_{n-1}F_n$ and $F_{n-1}F_nF_{n+1}$. The latter occurs $F_{n-5}$ times, the nullity is $2F_{n-4}-(n\bmod 2)$, and the unit multiplicity is $1+\fl{(F_{n-1}+F_{n+1}+3)/5}$. After permuting and differencing, each column differs from a common vector in at most three places. Three partitions of the columns yield the exact prime-power exponents. Motivated by Kimberling's question on the first two Wythoff columns, we also give the support, density and logarithmic counting error for every nonempty finite selection of columns at fixed modulus.


\par\endgroup

\section{From coverage to first entrance}\label{sec:intro}
In a comment dated June 4, 2025 on OEIS A035513, Clark Kimberling conjectured that the first two columns of the Wythoff array attain all $m^2$ residue pairs for every $m\ge2$ \cite{oeis}. This question prompted our study. Write $\ph=(1+\sqrt5)/2$, $\alpha=\ph^{-1}=\ph-1$, and $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$. We index the array from one \cite[\S5]{kim},
\begin{equation}\label{eq:array}
 T(n,k)=F_{k+1}\fl{n\ph}+F_k(n-1),\qquad n,k\ge1.
\end{equation}
The first two columns are an affine unimodular image of $(n,\fl{n\ph})$. For fixed $n\bmod m$, irrational rotation gives equal frequencies for all second residues. What arithmetic structure survives if we record only the \emph{first} visit to each pair?

\begin{definition}\label{def:tau}
Let $[x]_m\in\{0,\ldots,m-1\}$ represent $x$ modulo $m\ge1$. For $0\le p,q<m$ put
\begin{equation}\label{eq:tau}
 \tau_m(p,q)=\min\{k\in\Z_{\ge0}:p+km>0,\ \fl{(p+km)\ph}\equiv q\pmod m\}.
\end{equation}
\end{definition}
Thus $p+m\tau_m(p,q)$ is the first positive row index for the pair. At $p=0$ we start at $k=1$. Allowing time zero changes only entry $(0,0)$ and already affects the Smith form at $m=3$ (Example~\ref{ex:small}). The map to Wythoff pairs mixes indices, so all matrix operations use \eqref{eq:tau}.

\begin{theorem}[Complete Smith form]\label{thm:main}
Let $n\ge5$. Put
\begin{equation}\label{eq:scale}
 \begin{gathered}
 m=F_n,\quad h=F_{n-1},\quad s=F_{n-2},\quad g=F_{n+1}=m+h,\quad
 \varepsilon=[n]_2,\\
 \LN_n=h+g,\qquad T=\fl{(\LN_n+3)/5},\qquad
 u=T+1,\\
 a=h-T-1+\varepsilon,\qquad b=F_{n-5},\qquad c=2F_{n-4}-\varepsilon .
 \end{gathered}
\end{equation}
Here $\LN_n$ is the Lucas number. With $z^{[v]}$ denoting $v$ copies of $z$, we have
\begin{equation}\label{eq:snf}
 \snf(\tau_m)=\diag\big(1^{[u]},(hm)^{[a]},(hmg)^{[b]},0^{[c]}\big).
\end{equation}
For $n=1,2$ we have $m=1$ and form $(1)$. For $n=3,4$ the respective forms are $\diag(1,1)$ and $\diag(1,1,5)$.
\end{theorem}

\begin{example}[Positive returns]\label{ex:small}
Directly from \eqref{eq:tau},
\begin{equation}\label{eq:small}
 \tau_1=(1),\qquad \tau_2=\begin{pmatrix}2&1\\1&0\end{pmatrix},\qquad
 \tau_3=\begin{pmatrix}2&1&3\\1&0&2\\0&4&1\end{pmatrix}.
\end{equation}
For $m=3$, listing residues in each row until all three have occurred gives $(1,0,2)$, $(1,0,2)$ and $(0,2,0,2,1)$, starting at $k=1,0,0$, respectively. The two larger determinants are $-1$ and $-5$, and the leading two-row, two-column minor of $\tau_3$ is $-1$. Replacing its top left entry by zero would give determinant $11$.
\end{example}

\paragraph{Background and method.} Our interest in compositions of the two Wythoff sequences goes back to 2025. Fibonacci coefficients in these compositions are classical \cite[Theorem~13]{csh}. Kimberling gives the affine formula and the column description \cite[Theorems~5 and~10]{kim}. Dekking treats prescribed blocks of Zeckendorf digits via compound Wythoff and generalized Beatty sequences \cite[Theorems~2.1 and~2.3]{dek}. In June and July 2026 we obtained a direct rotation proof of coverage and studied its modular extensions. Section~\ref{sec:projection} gives the argument, including the counting error. Slater's gap and step problems \cite{slater} concern successive visits and spacings for a rotation. Here the relative placement of all the starting points and target intervals in one matrix is essential.

The proof of \eqref{eq:snf} starts by solving a first-visit problem with two possible congruences. Subtracting adjacent rows leaves a common vector and at most three point masses. Their endpoints determine which columns agree after normalization, and how further coincidences arise modulo $m,h,g$. The central step is to separate the coincident columns again by dividing their differences by the \emph{full} factor. We prove independence after this division by exhibiting the order in which the endpoint coordinates eliminate the columns. The integer matrix theory used to read off the invariant factors is standard \cite[\S2]{stanley}.

\section{Modular projections of the Wythoff array}\label{sec:projection}
\begin{lemma}[Rotation counts]\label{lem:rotation}
Let $\beta$ be irrational and $m\ge1$. Each pair $(p,q)$ modulo $m$ occurs among $(n,\fl{n\beta})$, $1\le n\le N$, with count $N/m^2+o(N)$ for fixed $m$. For $\beta=\ph$ the error is $O(\log(2+N))$ with an absolute constant. In particular every entry of $\tau_m$ is finite.
\end{lemma}
\begin{proof}
Use $p_*\in\{1,\ldots,m\}$ for $p$ and $0\le q<m$. Write $n=p_*+mt$. Then
\begin{equation}\label{eq:interval}
 \fl{n\beta}\equiv q\pmod m
 \quad\Longleftrightarrow\quad
 \{p_*\beta/m+t\beta\}\in [q/m,(q+1)/m).
\end{equation}
There are $B=N/m+O(1)$ consecutive choices of $t$ starting at zero. We include a block proof of the irrational-rotation estimate. For a reduced fraction $P/Q$ with $|\beta-P/Q|<1/Q^2$, each block of $Q$ iterates lies pointwise within circular distance $1/Q$ of a translated $Q$-point grid. The grid count in an arc differs from $Q$ times its length by at most one. Only grid points within $1/Q$ of either endpoint can change membership, at most six points. Thus the error per block is at most seven, uniformly in the start and arc.

Such denominators are unbounded. Among the $H+1$ fractional parts of $j\beta$ for $0\le j\le H$, two lie in the same one of $H$ equal half-open intervals. Their difference gives an approximation with denominator $q'\le H$ and error $<1/(Hq')$. Reduction preserves the required bound, and irrationality precludes bounded reduced denominators as $H\to\infty$. Splitting $B$ into blocks and a remainder bounds the error by $7B/Q+Q$. First let $B$ and then $Q$ tend to infinity after dividing by $B$.

For $\ph$ take $Q=F_j$, $P=F_{j+1}$, $j\ge2$. Consecutive Fibonacci numbers are coprime by the recurrence, and
\begin{equation}\label{eq:binet}
 F_j=(\ph^j-(-\alpha)^j)/\sqrt5,\qquad
 \ph F_j=F_{j+1}-(-\alpha)^j
\end{equation}
by the recurrence and initial values. In particular $F_j\alpha^j<1$. Greedily subtract the largest available Fibonacci length from the remainder. Each length is used at most once since $F_{j+1}\le2F_j$, and $F_{j+2}\ge2F_j$ gives $O(\log(2+B))$ blocks. This proves the estimate, also when $B=0$. Taking the first $F_j>7m$ gives at least one visit in each interval and hence $\tau_m(p,q)\le F_j$.
\end{proof}

\begin{theorem}[Support and frequencies]\label{thm:proj}
Fix $m\ge1$ and $1\le k_1<\cdots<k_\ell$, $\ell\ge2$. Set $d_i=k_i-k_1$ for $i>1$, $H=\gcd_{i>1}d_i$ and $G=\gcd(m,F_H)$. The integer coefficient matrix in \eqref{eq:array} has Smith factors $1,F_H$. A tuple $y$ occurs modulo $m$ exactly when some common $z\in\Z/m\Z$ satisfies
\begin{equation}\label{eq:support}
 y_i=F_{d_i-1}y_1+F_{d_i}z\quad (2\le i\le\ell).
\end{equation}
There are $m^2/G$ such tuples. Each has $G$ preimages in the residue plane and occurs in the first $N$ rows with count $NG/m^2+O(G\log(2+N))$. For a single column all $m$ residues occur, each with count $N/m+O(m\log(2+N))$.
\end{theorem}
\begin{proof}
On the input $(n,\fl{n\ph})$ the first pair has linear part $\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$ and translation $(-1,-1)$. Advancing an adjacent pair sends $(v,w)$ to $(w,v+w)$, again unimodular. Thus $(y_1,z)=(T(n,k_1),T(n,k_1+1))$ gives affine coordinates on the whole residue plane by Lemma~\ref{lem:rotation}. Iterating gives \eqref{eq:support}, including its sufficiency. A single projection has exactly $m$ preimages per residue.

In this basis the first coefficient row is $(1,0)$. Clearing the first column below it leaves the entries $F_{d_i}$ in the second column. Their gcd is $F_H$. Indeed, for $v\ge1,w\ge0$, induction gives $F_{v+w}=F_{v-1}F_w+F_vF_{w+1}$. Coprimality yields $\gcd(F_v,F_{v+w})=\gcd(F_v,F_w)$, so the Euclidean algorithm on indices proves the claim. Integer row operations now give the stated Smith factors. Modulo $m$ the kernel has size $G$, since multiplication by $F_H$ has that kernel size. All nonempty fibers are cosets of the kernel. Sum the estimates of Lemma~\ref{lem:rotation} over each fiber.
\end{proof}

\begin{corollary}[Two columns]\label{cor:pair}
For $1\le p<q$, put $d=q-p$, $G=\gcd(m,F_d)$. The single compatibility condition on the pair $(x,y)$ is
\begin{equation}\label{eq:pair}
 y\equiv F_{d-1}x\pmod G,
 \qquad\text{equivalently}\qquad
 y+F_q\equiv F_{d-1}(x+F_p)\pmod G.
\end{equation}
The support has size $m^2/G$ and each supported pair has natural density $G/m^2$. Coverage holds for every modulus precisely for $d=1,2$.
\end{corollary}
\begin{proof}
The image of multiplication by $F_d$ modulo $m$ consists of the multiples of $G$ by B\'ezout's identity. Use $F_q=F_{d-1}F_p+F_dF_{p+1}$ and Theorem~\ref{thm:proj}. For $d\ge3$ choose $m=F_d>1$, whereas $F_1=F_2=1$.
\end{proof}
For example, the pair at distance three has the obstruction $y\equiv x\pmod2$ at even moduli. At distance one, given $(x,y)$ we recover the address $(p,q)=(2x-y+1,y-x)$ modulo $m$ in \eqref{eq:tau} for the first two columns. This identifies the earliest row for Kimberling's pair.

\section{Solving the first-entrance problem}\label{sec:entrance}
From now on $n\ge5$ is the Fibonacci index in \eqref{eq:scale}. Define
\begin{equation}\label{eq:beatty}
 E(v)=\fl{\alpha v},\quad L(v)=\fl{\ph v}=v+E(v),\quad
 U(v)=\fl{\ph^2 v}=v+L(v)\qquad(v\in\Z_{\ge0}).
\end{equation}
Write $\delta=\alpha^n$, $\sigma=(-1)^n$, $\xi=\sigma\delta$. The identities we need are
\begin{equation}\label{eq:cassini}
 \alpha m=h-\xi,\quad \ph m=g-\xi,\quad \ph h=m+\ph\xi,
 \quad h^2-ms=\sigma,\quad \sqrt5\,m=\ph^n-\xi.
\end{equation}
Indeed \eqref{eq:binet} gives the real identities, and $F_{j-1}^2-F_jF_{j-2}$ changes sign at every step starting at $1$ for $j=2$. The numbers $h,m,g$ are pairwise coprime. Define the permuted matrix and a shifted column label by
\begin{equation}\label{eq:permute}
 A(i,r)=\tau_m([hi]_m,[hr]_m),\qquad x=[r-\varepsilon h]_m,\qquad 0\le i,r<m.
\end{equation}
Both permutations are fixed across the matrix. The extra label $x$ simply orders the same columns starting at $r=\varepsilon h$.

\begin{lemma}[Two thresholds]\label{lem:threshold}
Set $\ell_i=E(i)$, $y=[x+\ell_i]_m$ and $B_i=i+2\ell_i+1$. Then
\begin{equation}\label{eq:threshold}
 A(i,r)=
 \begin{cases}
 x+h-m\ind{x>s},& i=0,\\
 y+h\ind{y\ge B_i}-m\ind{y\ge B_i+s},&1\le i<m .
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
For $0<i<m$, $hi/m$ is at least $1/m$ from an integer and $|\alpha i-hi/m|<\delta<1/m$. Hence $\fl{hi/m}=E(i)$, also true at $0$, and $E(m-1)=h-1$. For a trial time $0\le j<g$ put $z=j-\ell_i$, so that the integer visited is $v=[hi]_m+jm=hi+mz$. Now
\begin{equation}\label{eq:trial}
 \ph v=mi+gz+\xi(\ph i-z),\qquad
 -\ph^n<-(g-1)\le\ph i-z\le\sqrt5\,(m-1)<\ph^n .
\end{equation}
Here $\ph^n=m+2h-\xi>g-1$ by \eqref{eq:cassini}, and $\ell_i\le\alpha i$ gives the upper bound. If $v>0$, the correction is nonzero since equality $\ph i=z$ forces $i=z=0$. Its floor is therefore $0$ or $-1$. For admissible trials, $\ph i-z>0$ means $j\le L(i)+\ell_i=B_i-1$. In the first region the floor of the correction is $-\varepsilon$ and in the second it is $-(1-\varepsilon)$. Since $g\equiv h$ and $h^{-1}\equiv\sigma h\pmod m$, the target $[hr]_m$ requires exactly
\begin{equation}\label{eq:regions}
 \begin{cases}
 j\equiv y\pmod m & (j<B_i),\\
 j\equiv y+h\pmod m & (j\ge B_i).
 \end{cases}
\end{equation}
For $i>0$, if $y<B_i$ then $y$ is first. Otherwise the first region has no solution and $y+h<g$ works. The only possible earlier choice in the second region is $y-s$, admissible exactly for $y\ge B_i+s$. At $i=0$ we need the least positive representative of $x+h$, so subtraction of $m$ requires $x>s$ strictly. Every selected time is below $g$, proving minimality without any assumption about later trials.
\end{proof}

\subsection{Open differences and three point masses}
Write $A_r$ for column $r$, $\mathbf 1$ for the column of ones, and $e_j$ for a coordinate vector, indexed from zero. For $0\le i\le m-2$ put
\begin{equation}\label{eq:difference}
 N_r=A_r-A(0,r)\mathbf 1,\qquad
 d_i=E(i+1)-E(i),\quad Z_r(i)=N_r(i+1)-N_r(i)-d_i.
\end{equation}
The differences of $N_r$ determine it by prefix sums since $N_r(0)=0$. In particular $N_r=N_{r'}$ exactly when $Z_r=Z_{r'}$. Also $\sum_i d_i=h-1$.

\begin{proposition}[Three-atom formula]\label{prop:atoms}
If $x\le s$, set $\eta=E(x)$ and $Q_r=0$. If $x>s$, put
\begin{equation}\label{eq:atoms}
 \begin{gathered}
 k=m-x,\quad \lambda=L(k),\quad
 \eta=\min(E(m-k),\lambda),\quad \kappa=\min(E(h-k),\lambda),\\
 Q_r=e_\kappa-e_\lambda,\qquad 1\le k<h .
 \end{gathered}
\end{equation}
Then, with $\Et_r=e_\eta$ and $W_r=\Et_r+Q_r$,
\begin{equation}\label{eq:three}
 Z_r=-h\Et_r+mQ_r=-hW_r+gQ_r,\qquad \sum_i(d_i+Z_r(i))=-1 .
\end{equation}
\end{proposition}
\begin{proof}
Before the reduction of $x+\ell_i$ modulo $m$ wraps around, at $i>0$ the two tests in \eqref{eq:threshold} read $x\ge L(i)+1$ and $x-s\ge L(i)+1$. For an integer $v\ge0$, $v\ge L(i)+1$ means $i<v/\ph$, or $i\le E(v)$ when $i>0$. For $v=0$ both tests in this equivalence are false. At $i=0$ the first indicator is always one and the second is one exactly for $x>s$. Thus the first indicator starts at $i=0$ even for $x=0$.

If $x\le s$ then $x+\ell_i\le s+h-1=m-1$. The second indicator vanishes throughout, so $A(i,r)=x+\ell_i+h\ind{i\le E(x)}$. If $x>s$, wrap occurs when $\ell_i\ge k$, or $i\ge L(k)+1$. After wrap $y=\ell_i-k<B_i$, so both tests fail. Including the initial row we have exactly
\begin{equation}\label{eq:prefix}
 A(i,r)=x+\ell_i-m\ind{i>\lambda}
                  +h\ind{i\le\eta}-m\ind{i\le\kappa}\qquad(x>s).
\end{equation}
All cutoff indices are in $[0,m-2]$, since $E(m-1)=h-1$ and $\ph(h-1)=m-\ph+\ph\xi<m-1$. Differencing a prefix ending at $j$ gives $-e_j$. This proves both minima and all signs in \eqref{eq:three}, including cancellation when $\kappa=\lambda$. The sum follows from $\sum_i d_i=h-1$.
\end{proof}

In the unshifted labels, even $n$ gives $x=r$ and the upper range uses $k=m-r$. For odd $n$, $h\le r<m$ gives $x=r-h$, while $r=0$ gives $x=s$ with no edge. Only $0<r<h$ uses \eqref{eq:atoms}, now with $x=r+s$, $k=h-r$. In particular $r=0$ in this last parity requires no vector at the possibly out-of-range index $L(h)$.

\section{Exact endpoints and column classes}\label{sec:endpoint}
Put $t=F_{n-3}$ and $f=F_{n-4}$. Thus $s=t+f$, $h=2t+f$, $m=3t+2f$ and $b=t-f$. We first isolate the floor identities that govern the two boundaries in \eqref{eq:atoms}.

\begin{lemma}[Beatty fibers]\label{lem:beatty}
On the nonnegative integers $E^{-1}(0)=\{0,1\}$. For $j\ge1$ the fiber is the integer interval $[L(j)+1,L(j+1)]$. It has two points precisely for $j=L(v)$, $v\ge1$, and then equals $\{U(v),U(v)+1\}$. For $v\ge1$,
\begin{equation}\label{eq:beattyident}
 L(L(v))=v+L(v)-1,\qquad
 U(f)=s-1+\varepsilon,\qquad E(s)=L(f)=t-1+\varepsilon .
\end{equation}
The positive values of $L$ and $U$ partition the positive integers. The support of $d$ consists of the positive values of $L$ up to $m-2$.
\end{lemma}
\begin{proof}
The fiber endpoints follow by solving $j\le\alpha i<j+1$. Its length for $j>0$ is $1+E(j+1)-E(j)$, and the difference $E(j+1)-E(j)$ is one just when $j<\ph v<j+1$ for some positive integer $v$. Writing $\theta=\{\ph v\}$ gives $\ph L(v)=v+L(v)-\alpha\theta$, proving the first identity and the doubleton formula. By \eqref{eq:binet}, $\ph^2 f=s-(-\alpha)^{n-4}$ and $\alpha s=t-(-\alpha)^{n-2}$, giving the other identities. Finally the number of positive values up to $j$ in the two lists, counted with multiplicity, is $\fl{(j+1)/\ph}+\fl{(j+1)/\ph^2}=j$. Subtract consecutive counts.
\end{proof}

\begin{lemma}[Two cuts]\label{lem:cuts}
Set
\begin{equation}\label{eq:cuts}
 D=\ph+2,\qquad k_0=\cl{(h+1)/D},\qquad
 k_1=\fl{(m+1)/D},\qquad J=T-1 .
\end{equation}
For $1\le k<h$, $Q_r\ne0$ exactly for $k\ge k_0$. Also $\eta=\lambda$ exactly for $k\le k_1$. We have $f<k_0<h$ and $t\le k_1<h$. If $n\ge6$ then $k_0\le k_1$. At $n=5$ the cuts are $2,1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:beatty}, for $v\ge0$ we have $E(v)<L(k)$ if and only if $v\le L(L(k))=k+L(k)-1$. Thus
\begin{equation}\label{eq:floorcuts}
 \begin{aligned}
 E(h-k)<L(k)&\iff h+1\le 2k+L(k)=\fl{Dk},\\
 E(m-k)\ge L(k)&\iff m\ge 2k+L(k)=\fl{Dk}.
 \end{aligned}
\end{equation}
Since $Dk$ is irrational these give the cuts as stated. Now $\fl{Df}=f+U(f)\le f+s\le h$ and $\fl{Dt}=2t+L(t)\le 3t+f\le m$ by \eqref{eq:binet}. Also $D(h-1)>h+1$ and $Dh>m+1$ since $h\ge3$, $m<2h$. Since $Dk_0<h+1+D$, for $s\ge4$ we have $Dk_0<m+1$. For $n=6$ both cuts are $2$, and $n=5$ is immediate.
\end{proof}

\begin{lemma}[Lucas rounding]\label{lem:round}
We have $k_0=h-J$. The array below gives the remaining endpoints. In it $\rho=\LN_n-5J$, $z=5k_1-(2m-h)$, and $R(j)=m-j-2E(j)$.
\begin{equation}\label{eq:round}
\begin{array}{c|rr|rrr|rr}
 [n]_4 & \rho & z & L(k_0-1)-k_1& L(k_0)-k_1&E(J)-k_1 & R(J)&R(J+1)\\ \hline
 0& 2& 1&-2&0&-1&2&-1\\
 1& 6&-2& 0&2&-1&4& 1\\
 2& 3&-1&-1&1&-1&3& 0\\
 3& 4&-3& 0&1& 0&2& 1
\end{array}
\end{equation}
\end{lemma}
\begin{proof}
The Lucas recurrence starting at $2,1$ gives $2,1,3,4,2,1$ modulo $5$, hence the first numeric column from $T=\fl{(\LN_n+3)/5}$. Use the \emph{listed} $z$ for now. Since $2m-h=\LN_{n-1}$, the following are integers,
\begin{equation}\label{eq:roundAB}
 \mu=h-J=(3h-m+\rho)/5,\qquad \nu=(2m-h+z)/5 .
\end{equation}
Substituting \eqref{eq:cassini} gives
\begin{equation}\label{eq:residuals}
\begin{aligned}
 D\mu-h&=(D\rho+(3\ph+1)\xi)/5,&
 D\nu-m&=D(z-\xi)/5,\\
 X:=\ph \mu-\nu&=(\ph\rho-z+(3\ph+1)\xi)/5,&
 Y:=\alpha J-\nu&=(\sqrt5\,\xi-\alpha\rho-z)/5 .
\end{aligned}
\end{equation}
For clarity, $1.618<\ph<1.619$ and $|\xi|<0.091$ follow by squaring and using $\alpha^5<0.091$. Thus $1<D\mu-h<1+D$ and $1-D<D\nu-m<1$, proving $\mu=k_0$, $\nu=k_1$. To check every floor, the terms involving $\xi$ in $X,Y$ have absolute values below $0.107,0.041$, respectively. With $\xi<0$ in the last row, the same rational bounds give, in row order,
\begin{equation}\label{eq:ranges}
\begin{aligned}
 X&\in(0.33,0.56),\ (2.23,2.46),\ (1.06,1.29),\ (1.78,1.90),\\
 Y&\in(-0.49,-0.40),\ (-0.39,-0.29),\ (-0.22,-0.12),\ (0.06,0.15).
\end{aligned}
\end{equation}
Taking floors of $X-\ph,X,Y$ proves the middle three columns. Finally $R(J)=(\rho-2z)/5-2\fl{Y}$ and $R(J+1)=(\rho-2z)/5-1-2\fl{Y+\alpha}$, as required.
\end{proof}

\begin{proposition}[All normalized classes]\label{prop:classes}
In the $x$ labels the nonsingleton classes of equal $N_r$ are precisely
\begin{equation}\label{eq:classes}
 \{0,1\},\qquad
 \big(\{U(v),U(v)+1\}\cap[0,s]\big)\cup\{m-v\},\quad 1\le v\le f .
\end{equation}
Thus the number of classes is $K=m-2f-1+\varepsilon=3t-1+\varepsilon$. The original column labels are recovered by $r=[x+\varepsilon h]_m$.
\end{proposition}
\begin{proof}
Reducing $Z_r$ modulo $m$ determines $\eta$, since $h$ is a unit. It then determines $Q_r$ over the integers by \eqref{eq:three}. Each nonzero $Q_r$ has a unique negative position $L(k)$ determining $k$, so its class is a singleton. When $1\le k<k_0$, we have $E(m-k)\ge E(h-k)\ge L(k)$, giving $Q_r=0$ and $\eta=L(k)$. The low labels $0\le x\le s$ supply exactly the coordinates $0,\ldots,L(f)$, by Lemma~\ref{lem:beatty} and the unit steps of $E$. Hence exactly $k=1,\ldots,f$ join low fibers, as $k_0>f$. The same lemma lists all repeated low fibers. At $v=f$ the low pair is truncated to one point precisely for odd $n$, because $U(f)=s-1+\varepsilon$. Thus the loss of labels is $1+2f-\varepsilon$.
\end{proof}

Choose the least original label in each class, forming a set $\mathcal R$. We now have the rectangular matrix
\begin{equation}\label{eq:C}
 C=(C_r)_{r\in\mathcal R},\qquad C_r=d+Z_r,\qquad C\in\Z^{(m-1)\times K}.
\end{equation}
\begin{lemma}[Integral splitting]\label{lem:split}
Under unimodular row and column operations,
\begin{equation}\label{eq:split}
 \tau_m\ZZ
 \begin{pmatrix}1&0&0\\0&C&0_{(m-1)\times c}\end{pmatrix},
 \qquad c=m-K-1.
\end{equation}
\end{lemma}
\begin{proof}
Let $r_0=\varepsilon h$ and $r_1=r_0+1<m$. Their shifted labels are $0,1$, so $N_{r_0}=N_{r_1}$, and \eqref{eq:threshold} gives $A(0,r_1)-A(0,r_0)=1$. Replace column $r_1$ by its difference from column $r_0$, obtaining $\mathbf1$. Column $r_0$ remains, so every class still has its representative. Subtract $A(0,r)$ times the new column from every other column $r$, then subtract row zero from each lower row. This isolates the unit. Subtract the representative from every other member of each remaining class. In the lower block subtract each row from the next, working upwards from the last row. This gives \eqref{eq:C}, with inverse given by prefix sums. All operations, including the original permutations, are integral and invertible.
\end{proof}

\section{Endpoint separation and the three forests}\label{sec:forests}
Use the representatives $\mathcal R$ throughout. We call $\Et_r,Q_r,W_r$ the three signatures of a column. A signature $W_r$ is called pure if it is a single coordinate vector. The highest coordinate of a nonzero vector is its largest index with nonzero entry.

\begin{lemma}[Entrance coordinates]\label{lem:entrances}
The set of all $\eta$ is $[0,J]\cap\Z$. There are exactly $J$ nonzero $Q_r$, with distinct highest coordinates $\lambda=L(k)$, $k_0\le k<h$. The set of $\eta$ for $Q_r=0$ is
\begin{equation}\label{eq:low}
 P_0=\{0,\ldots,L(f)\}\cup\{L(k): f<k<k_0\},
 \qquad \max P_0=L(k_0-1).
\end{equation}
If a nonzero edge has $\lambda\le J$, then $\eta=\lambda$ and it has the smallest endpoint among all columns with this $\eta$, counting a zero edge as having endpoint $-\infty$.
\end{lemma}
\begin{proof}
The edge count is $h-k_0=J$ by Lemmas~\ref{lem:cuts} and~\ref{lem:round}. Formula \eqref{eq:low} follows from the proof of Proposition~\ref{prop:classes}. For an integer $j\ge1$, the simultaneous inequalities $E(m-k)\ge j$, $L(k)\ge j$ mean exactly
\begin{equation}\label{eq:J}
 E(j)+1\le k\le m-L(j)-1.
\end{equation}
This interval contains an integer exactly when $j+2E(j)\le m-2$, that is, $R(j)\ge2$. Since $R$ strictly decreases, \eqref{eq:round} shows that this holds precisely for $1\le j\le J$. In this range $k=E(j)+1$ is admissible, as $1\le E(j)+1\le j\le J=h-k_0<h$. The low range also satisfies the upper bound $J$, because $E(s)$ is the same minimum at the formal value $k=h$ (where $L(h)\ge h>E(s)$), and \eqref{eq:J} already bounds the unrestricted maximum. As $x$ increases from zero, $\eta$ starts at zero and can increase by at most one per step. Indeed $E(x)$ has this property, the other bound $L(m-x)$ decreases, and its introduction at $x=s+1$ can only lower the value. All intermediate levels therefore occur. Passing to representatives preserves these levels.

Take $k^*=E(J)+1$ in \eqref{eq:J}. If $L(k)\le J$ then $k\le k^*$ by strict increase of $L$ and $L(k^*)\ge J$. Hence $E(m-k)\ge J$ and $\eta=L(k)$. No smaller endpoint can give that $\eta$, since an edge always has $\eta\le\lambda$ and every zero-edge coordinate is below $L(k_0)$. Distinct edges have distinct endpoints.
\end{proof}

\begin{lemma}[Pure and nonpure signatures]\label{lem:pure}
The pure $W$ coordinates are exactly $0,\ldots,P$ with $P=k_1-1+\varepsilon$. Every nonzero $Q$ has $\lambda>P$. For such an edge $W$ is pure if and only if $k\le k_1$. Each nonpure $W$ has a distinct negative entry $-1$ at its highest coordinate $\lambda$. In particular
\begin{equation}\label{eq:counts}
 |\Et(\mathcal R)|=|Q(\mathcal R)|=T,\qquad
 |W(\mathcal R)|=h-1+\varepsilon=K-b .
\end{equation}
\end{lemma}
\begin{proof}
On a nonzero edge $\kappa<\lambda$ and $\eta\le\lambda$. Cancellation in $W=e_\eta+e_\kappa-e_\lambda$ is equivalent to $\eta=\lambda$, exactly the second cut in Lemma~\ref{lem:cuts}. For $n\ge6$, the edges with $k_0\le k\le k_1$ supply every pure coordinate from $E(h-k_1)$ to $E(h-k_0)=E(J)$, since $\kappa=E(h-k)$ changes by at most one. Their lower limit is at most $E(s)=L(f)$ by $k_1\ge t=h-s$. They therefore join the initial interval of $P_0$ without a gap. In the four rows of \eqref{eq:round}, respectively,
\begin{equation}\label{eq:separate}
 \big(E(J)-P,\ L(k_0-1)-P,\ L(k_0)-P\big)
  =(0,-1,1),\ (-1,0,2),\ (0,0,2),\ (0,0,1).
\end{equation}
Consequently at most the last coordinate is missing after joining these intervals, and in that case $L(k_0-1)$ supplies it. No coordinate of $P_0$ exceeds $P$, and $L(k_0)>P$. For $n=5$ the zero-edge coordinates are $0,1$ and the only nonzero edge has $(\kappa,\eta,\lambda)=(0,1,3)$. Here $P=1$ and there are no cancelling edges. In both cases the number of nonpure signatures is $h-1-k_1$. Adding $P+1$ gives $h-1+\varepsilon$ and $3t-h=t-f=b$ proves \eqref{eq:counts} together with Lemma~\ref{lem:entrances}.
\end{proof}

\begin{proposition}[Forests and difference columns]\label{prop:forest}
The edges $\kappa\to\lambda$ of the nonzero $Q$ form a forest. So do the two bipartite graphs having one edge per representative, joining its $\Et$ to its $Q$, or its $W$ to its $Q$, on separate copies of the signature sets. In each $\Et$ or $W$ fiber choose the root $r'$ of smallest endpoint, with zero edges first. The differences $Q_r-Q_{r'}$ for nonroots have pairwise distinct highest coordinates within each construction. These coordinates exceed $J$ in the $\Et$ construction and $P$ in the $W$ construction. In the latter they are also distinct from every negative coordinate of a nonpure $W$.
\end{proposition}
\begin{proof}
The largest vertex on an undirected cycle of coordinate edges would receive two edges, impossible by uniqueness of $\lambda$. Each bipartite graph has no parallel edges, since the two signatures determine $(\Et,Q)$ and hence the class. Only $Q=0$ can have degree greater than one on the $Q$ side, ruling out a cycle. For each nonroot the term $-e_\lambda$ survives above all other terms of the difference. By Lemma~\ref{lem:entrances}, every edge with $\lambda\le J$ is already its $\Et$ root. Only pure $W$ can repeat by Lemma~\ref{lem:pure}, and its nonroot edges are disjoint from the nonpure ones. This proves the stronger coordinate assertions.
\end{proof}

\section{Triangular minors and rank away from the three factors}\label{sec:good}
A family of columns with distinct highest coordinates has a triangular minor on those rows. In decreasing order each selected row is a leaf, meaning it has a single nonzero entry among the remaining columns. We use this observation over fields where the selected entries are units.

\begin{proposition}[A minor of the defect columns]\label{prop:good}
Put $w=k_1-k_0+1$, $v=h-1-k_1$ and $z_0=K-J$. The matrix $Z=(Z_r)_{r\in\mathcal R}$ has a minor of order $K$ with absolute value
\begin{equation}\label{eq:Zminor}
 h^{z_0}g^w m^v .
\end{equation}
Over any field of characteristic zero or characteristic $p\nmid hmg$, $C$ has rank $K$ and $\tau_m$ has rank $3t+\varepsilon$.
\end{proposition}
\begin{proof}
There are $J$ edges, of which $w$ have $\eta=\lambda$ and $v$ have $\eta<\lambda$. Their highest entries in $Z$ are $-g$ and $-m$, respectively. The other $z_0$ columns are $-he_j$ at distinct $j\in P_0$ below all edge endpoints. This proves \eqref{eq:Zminor}. In a relation $\sum x_r C_r=0$, summing coordinates first gives $-\sum x_r=0$ by \eqref{eq:three}. Thus $\sum x_r Z_r=0$, so the minor forces every coefficient to vanish. Apply Lemma~\ref{lem:split}.
\end{proof}

The common vector $d$ can even be retained as a separate column for $n\ge6$. We give the explicit leaf order since it isolates a unit minor locally without taking coordinate sums, and explains the small-scale restriction.

\begin{proposition}[A leaf for the augmented matrix]\label{prop:key}
For $n\ge6$, $[d\mid Z]$ and $[d\mid C]$ have a common set of $K+1$ rows on which their determinants have absolute value
\begin{equation}\label{eq:keyminor}
 h^{z_0+1}g^w m^{v-1}.
\end{equation}
\end{proposition}
\begin{proof}
For the special column $r_*$ let $k_*=m-[r_*-\varepsilon h]_m$. The entries below specify $r_*$ and the row $H_*$ at which its coefficient is $-h$.
\begin{equation}\label{eq:key}
 (r_*,k_*,H_*)=
 \begin{cases}
 (4,4,2)& n=6,\\
 (12,9,7)& n=8,\\
 (s-f+1,s-1,s)& n\ge7,\ \varepsilon=1,\\
 (h-f-1,s+f+1,2f-1)& n\ge10,\ \varepsilon=0 .
 \end{cases}
\end{equation}
We verify
\begin{equation}\label{eq:keytests}
 1\le k_*<h,\qquad L(k_*)>J,\qquad
 H_*=E(m-k_*)>E(J),\qquad H_*\in U(\Z_{>0}).
\end{equation}
For $n=6,8$, the triples $(\kappa,\eta,\lambda)$ are $(0,2,6),(2,7,14)$, with $J=3,9$ respectively and $H_*=U(1),U(3)$. For the general rows of \eqref{eq:key}, $k_*<h$ follows from $t\ge1$ in the odd case and $b=t-f>1$ in the even case. Since $\LN_n=\sqrt5\,m+2\xi$, we have $J=(\LN_n-\rho)/5<m/\sqrt5$. For $n\ge9$, $s\ge13$ gives
\begin{equation}\label{eq:keybound}
 L(k_*)\ge L(s-1)>\ph(s-1)-1>3s/\sqrt5\ge m/\sqrt5 .
\end{equation}
At $n=7$ we have $L(4)=6>5=J$. Thus $k_*$ belongs to the nonzero edges. Indeed $L(k_0-1)\le J$ by \eqref{eq:low} and Lemma~\ref{lem:entrances}.

For odd $n\ge7$, $m-k_*=h+1$ and $\alpha(h+1)=s+\alpha-\alpha^{n-1}$, giving $H_*=s=U(f)$. Also $E(J)\le k_1<s$ since $m+1\le3s+1<Ds$. For even $n\ge10$, $m-k_*=2t-1$ and $\alpha(2t-1)=2f+2\alpha^{n-3}-\alpha$, giving $H_*=2f-1$. To see that this is an upper Wythoff value, use \eqref{eq:binet} to obtain
\begin{equation}\label{eq:keyupper}
 \ph^2(b+F_{n-8})=t+F_{n-6}+\alpha^{n-5}-\alpha^{n-8}
                  =2f+\alpha^{n-5}-\alpha^{n-8}.
\end{equation}
The correction lies in $(-1,0)$. Moreover $b\le2F_{n-6}=2(f-b)$, so $m=5f+3b\le7f$. Since $f\ge8$, $m+1<2Df$, giving $E(J)=k_1-1<2f-1$. This completes \eqref{eq:keytests}.

No $\kappa$ of a nonzero edge exceeds $E(h-k_0)=E(J)$. The row $H_*$ is outside the support of $d$ and all $L(k)$ by Lemma~\ref{lem:beatty}. Its $E$ fiber is a singleton, so only the indicated column can have $\eta=H_*$. Indeed the other possibility for $\eta$ would be a value of $L$. As $E(m-k_*)\le J$ here, the indicated column does have this entry. To see this last inequality directly, $L(k_*)>J$ and the minimum of $L(k_*)$ and $E(m-k_*)$ is at most $J$. Thus $H_*$ is a leaf. After its column is removed, row $L(k_*)>J$ touches only $d$, with entry $1$. Peel $d$, then the other edges by decreasing endpoint, and finally the zero edges. The special column replaced one $-m$ pivot by $-h$, giving \eqref{eq:keyminor}. Adding $d$ to each defect column preserves the determinant on these rows.
\end{proof}

For $n=5$, $d=e_1+e_3$, and the three defects are $-3e_0,-3e_1,5e_0-3e_1-5e_3$. Thus the augmented matrix has rank only three over $\Q$. Proposition~\ref{prop:good} still applies.

\section{Local division and the Smith factors}\label{sec:smith}
\subsection{Integer operations and valuations}
We recall the integer reduction and write $v_p$ for the valuation with $v_p(p)=1$. For an integer matrix $B$, let $\Delta_i(B)$ be the nonnegative gcd of its $i$-rowed square minors, with $\Delta_0=1$ and gcd zero for an all-zero family. Elementary integer row and column operations preserve these gcds. By multilinearity every new minor is an integer linear combination of old ones, and the reverse operation gives the other divisibility.

Move a nonzero entry to the upper left and make it positive. Divide the other entries of its column and row by the pivot with remainder, subtracting integer multiples of the pivot row or column. Any nonzero remainder can replace the pivot with a smaller positive one, after a swap and possible sign change. When the rest of the first row and column vanish, if a remaining entry is not divisible by the pivot, add its row to the first row. The first entry is unchanged and column division produces a smaller nonzero remainder. Each restart decreases a positive integer. Eventually the pivot divides the whole remaining block, so recursion there gives positive entries $d_1\mid\cdots\mid d_r$ followed by zeros. Indeed operations in that block preserve divisibility by the preceding pivot. In this diagonal form $\Delta_i=d_1\cdots d_i$ for $i\le r$, proving uniqueness.

\begin{lemma}[Division of fiber differences]\label{lem:local}
Partition the $K$ columns of an integer matrix $B$ into $K-D'$ nonempty fibers. Keep one root per fiber and replace the remaining $D'$ columns by their differences from their roots. Suppose each difference is divisible by $q\ge2$. Let $\widehat B$ retain the roots and divide these differences by $q$. If $\widehat B$ has full column rank modulo a prime $p\mid q$, the valuations of the $K$ nonzero Smith factors of $B$ are $K-D'$ zeros followed by $D'$ copies of $v_p(q)$.
\end{lemma}
\begin{proof}
Root subtraction is unimodular. For any $1\le i\le K$, at least $j=\max(0,i-(K-D'))$ divided columns must occur in an $i$-column choice. Before division every corresponding minor has valuation at least $jv_p(q)$. Choose exactly $j$ such columns, completing the choice with roots. They are independent modulo $p$ after division as a subset of a full column family. Some $i$ rows thus give a unit determinant modulo $p$. Restoring the factors gives equality, so $v_p(\Delta_i(B))=jv_p(q)$. Successive differences prove the lemma. In particular a full factor has been accounted for even when $p^2\mid q$.
\end{proof}

\subsection{Independence after division}
\begin{theorem}[Three local calculations]\label{thm:local}
For $C$ in \eqref{eq:C}, group by $\Et,Q,W$ and divide the differences by $m,h,g$, respectively. For $\Et,W$ use the roots of Proposition~\ref{prop:forest}, and for $Q$ choose any roots. In each case the resulting matrix has full column rank modulo every prime dividing the chosen divisor. The numbers of divided columns are respectively $K-T,K-T,b$.
\end{theorem}
\begin{proof}
The counts follow from \eqref{eq:counts}. Write $r'$ for the root in the group containing $r$. In all three calculations each root $C_{r'}$ has coordinate sum $-1$, and every divided difference has sum zero over $\Z$. Thus, in any relation over $\F_p$, the root coefficients sum to zero. We may remove their common summand $d$ from the relation \emph{before} using any highest coordinate. This step is necessary since $d$ can meet the pivot rows.

\smallskip\noindent\emph{Primes dividing $m$.} Equal $\Et$ gives
\begin{equation}\label{eq:mchannel}
 (C_r-C_{r'})/m=Q_r-Q_{r'},\qquad C_{r'}-d\equiv-h\Et_{r'}\pmod p.
\end{equation}
By Proposition~\ref{prop:forest}, the differences have distinct highest coordinates above $J$, with entry $-1$. The remaining root terms are supported at $0,\ldots,J$. Taking the largest outstanding coordinate successively forces every difference coefficient to be zero. The root terms are distinct coordinate vectors multiplied by the unit $-h$, so their coefficients vanish.

\smallskip\noindent\emph{Primes dividing $h$.} Only the fiber $Q=0$ can repeat. We have
\begin{equation}\label{eq:hchannel}
 (C_r-C_{r'})/h=-(\Et_r-\Et_{r'}),\qquad C_{r'}-d\equiv m Q_{r'}\pmod p .
\end{equation}
The differences are supported on $P_0$. Every nonzero $mQ_{r'}$ has a distinct highest coordinate above $P_0$ with entry $-m$, a unit. Descending elimination removes all of them. The remaining differences are independent since each nonroot coordinate in $P_0$ occurs in just its own difference. The coefficient of the zero-edge root now vanishes by the original sum of root coefficients.

\smallskip\noindent\emph{Primes dividing $g$.} Use the second expression in \eqref{eq:three} to obtain
\begin{equation}\label{eq:gchannel}
 (C_r-C_{r'})/g=Q_r-Q_{r'},\qquad C_{r'}-d\equiv-hW_{r'}\pmod p.
\end{equation}
Here the differences and the nonpure root terms must be considered together. Their highest coordinates are pairwise distinct and above $P$ by Lemma~\ref{lem:pure} and Proposition~\ref{prop:forest}. Their highest entries are $-1$ and $h$, both units. Descending elimination of this combined list leaves the pure root terms $-he_j$, one for each $0\le j\le P$. They are independent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Example~\ref{ex:small} handles the initial cases. For $n\ge5$, Proposition~\ref{prop:good} excludes all primes outside $hmg$ from the factors of $C$. By Theorem~\ref{thm:local} and Lemma~\ref{lem:local}, at each prime dividing $hm$ precisely the last $K-T$ factors have positive valuation, equal to $v_p(hm)$. At each prime dividing $g$ precisely the last $b$ have valuation $v_p(g)>0$, the rest having valuation zero. These statements use pairwise coprimality and the ordering by divisibility. The two tails are nested, since
\begin{equation}\label{eq:tails}
 K-T-b=h-1+\varepsilon-T=k_0-2+\varepsilon=a\ge0 .
\end{equation}
Indeed $k_0>f\ge1$. Thus $C$ has $T$ unit factors, $a$ copies of $hm$ and $b$ copies of $hmg$. The isolated unit and $c$ zero columns of \eqref{eq:split} give \eqref{eq:snf}.
\end{proof}

\section{Consequences and examples}\label{sec:consequences}
\begin{corollary}[Ranks and determinantal divisors]\label{cor:rank}
For $n\ge5$ let $r=u+a+b=3F_{n-3}+\varepsilon$. For any finite field $k$ of characteristic $p$,
\begin{equation}\label{eq:rank}
 \rank_k\tau_m=
 \begin{cases}
 T+1 &p\mid hm,\\
 h+\varepsilon &p\mid g,\\
 r &p\nmid hmg.
 \end{cases}
\end{equation}
For $n\ge6$ the rank drops from $r$ exactly at the primes dividing $hmg$. For $n=5$ it drops only at $3,5$, for $n=4$ only at $5$, and for $n=1,2,3$ it never drops. For $n\ge5$ and $0\le i\le m$, writing $x_+=\max(x,0)$,
\begin{equation}\label{eq:divisors}
 \Delta_i(\tau_m)=
 \begin{cases}
 (hm)^{(i-u)_+}g^{(i-u-a)_+}&i\le r,\\
 0&i>r .
 \end{cases}
\end{equation}
\end{corollary}
\begin{proof}
Count the diagonal entries nonzero in $k$ and multiply the first $i$ entries over $\Z$. For $n\ge6$, $b=F_{n-5}>0$ ensures both tails are nonempty. For $n=5$ we have $b=0$, $a=1$. The smaller forms are in Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}[Integral kernel and cokernel]\label{cor:groups}
For $n\ge5$ we have
\begin{equation}\label{eq:groups}
 \ker_{\Z}\tau_m\cong\Z^c,\qquad
 \coker_{\Z}\tau_m\cong\Z^c\oplus(\Z/hm\Z)^a\oplus(\Z/hmg\Z)^b .
\end{equation}
The right kernel has an integral basis supported on at most four coordinates per vector.
\end{corollary}
\begin{proof}
The groups follow from the diagonal presentation. In the $A$ coordinates put $v_0=e_{r_1}-e_{r_0}$ as in Lemma~\ref{lem:split}. For every $j\notin\mathcal R\cup\{r_1\}$, with class representative $j'$, take
\begin{equation}\label{eq:basis}
 e_j-e_{j'}-\big(A(0,j)-A(0,j')\big)v_0 .
\end{equation}
These are the images of the zero-column basis vectors under the unimodular column change in \eqref{eq:split}. Since $C$ has full column rank, they give the entire kernel over $\Z$. Replacing each $e_i$ by $e_{[hi]_m}$ takes them back to the original columns.
\end{proof}

\begin{corollary}[Congruences]\label{cor:congruences}
For $n\ge5$ and $M\ge2$, the size of the kernel modulo $M$ is
\begin{equation}\label{eq:mod}
 M^c\gcd(M,hm)^a\gcd(M,hmg)^b .
\end{equation}
For a specified right side $y$, choose unimodular $S,V$ with $S\tau_m V=\diag(d_1,\ldots,d_m)$ in Smith order. Then $\tau_m x\equiv y\pmod M$ is solvable exactly when $\gcd(M,d_i)$ divides the $i$th entry of $Sy$ for every $i$, including $d_i=0$. Every solvable system has the number of solutions in \eqref{eq:mod}.
\end{corollary}
\begin{proof}
Track the row operations on $y$ and write $x=Vz$. Each scalar congruence for $z_i$ has zero or $\gcd(M,d_i)$ solutions by B\'ezout's identity, with a zero diagonal requiring the transformed entry to vanish modulo $M$. Both changes are invertible modulo $M$. Multiplication of the counts proves the claim.
\end{proof}

\begin{example}[Two neighboring scales]\label{ex:scales}
For $n=6$ we have $(m,h,g)=(8,5,13)$. The representatives are $0,2,4,5,6$, and $d=e_1+e_3+e_4+e_6$. In this order the defects are
\begin{equation}\label{eq:example8}
 -5e_0,\quad -5e_1,\quad 8e_0-5e_2-8e_6,\quad
 8e_1-5e_3-8e_4,\quad 8e_1-13e_3 .
\end{equation}
For instance $r=4$ addresses $q=4$. At $i=1$ the row is $p=5$ and $k=9$ in \eqref{eq:tau} gives $\fl{77\ph}=124$. The thresholds $y=4$, $B_1=2$, $B_1+s=5$ certify this is the first visit. We have $\Et_5=\Et_6$ with $Z_5-Z_6=8(e_3-e_4)$, and $W_2=W_6$ with $Z_6-Z_2=13(e_1-e_3)$. Here the Smith form is $\diag(1^{[5]},520,0^{[2]})$. In particular the unique positive $2$-adic exponent among the nonzero factors is three.

For $n=7$ the original labels of the nonsingletons are $\{8,9\}$, $\{7,10,11\}$ and $\{0,6\}$. The cuts are $k_0=k_1=3$. The edge with $k=3$ has $(\kappa,\eta,\lambda)=(3,4,4)$ and folds to $e_3$, already present at $r=0$. The form is $\diag(1^{[7]},104^{[2]},2184,0^{[3]})$.
\end{example}

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}